\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usetikzlibrary{arrows.meta,positioning}
\colorlet{ink}{black}
\colorlet{sea}{black}
\usepackage[hidelinks,pdftitle={Equivalence and identifiability of continuous Lyapunov models with feedback and correlated noise}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{^{\mathsf T}}
\DeclareMathOperator{\rank}{rank}\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}\DeclareMathOperator{\spn}{span}

\tikzset{every picture/.style={>=Stealth,thick,draw=ink},pt/.style={circle,draw=ink,fill=white,inner sep=2pt,minimum size=6mm,font=\small},hi/.style={pt,fill=sea!13,draw=sea}}
\author{}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={}}
\begin{document}
\begin{center}
{\LARGE Equivalence and identifiability of continuous\\[3pt]
Lyapunov models with feedback and correlated noise\par}
\vspace{1em}
January 2, 2027
\end{center}
\begin{abstract}
In Problem~5.6, Am\'endola, Boege, Hollering and Misra ask how feedback and correlated noise affect equivalence of stationary covariance models. We fix any positive definite driving covariance and allow cycles of length three or more, excluding reciprocal pairs. Two labelled graphs are equivalent exactly when they have the same adjacencies and differ only inside disjoint tournaments determined by the first graph and the noise zeros. A cubic algorithm finds them. No fixed bound on the size of induced subgraphs suffices. We estimate the frequency of ambiguous orientations under two uniform graph distributions. For known supports with reciprocal pairs, signed sums over walks give the generic dimension of the drift fibre. We also determine when a noise reference or a single time statistic distinguishes orientations. Lean verifies both directions of the classification, the DAG limits given Robinson's asymptotic, the rank and sampling tests, both reference designs and the filter results. The cyclic limits use finite counts proved on paper.
\end{abstract}
\section{One covariance, two orientations}
Suppose we measure two molecular concentrations in each of many cells at steady state, observing each cell only once. If we knew the exact covariance of the two concentrations, could we tell which one drives the other?

Consider the stationary linear diffusion $dX_t=MX_t\,dt+\Sigma\,dW_t$, where $W_t$ is standard Brownian motion and $C=\Sigma\Sigma\T\succ0$ is known. The stationary covariance $S=\E[X_tX_t\T]$ satisfies \mbox{$MS+SM\T=-C$}. With $C=2I$, the two drifts
\begin{equation}\label{pair}
 A=\begin{pmatrix}-1&0\\1&-2\end{pmatrix},\qquad
 B=\begin{pmatrix}-3/2&3/2\\0&-3/2\end{pmatrix}
 \quad\text{both yield}\quad
 S=\begin{pmatrix}1&1/3\\1/3&2/3\end{pmatrix}.
\end{equation}
In $A$, coordinate 1 drives 2. In $B$, coordinate 2 drives 1. The ambiguity extends beyond this example. Either orientation can realize \emph{every} symmetric positive definite (SPD) covariance on two labels. Which reversals retain that freedom in a larger network?

\paragraph{Graphs and observations.}
An arrow $j\to i$ permits the coefficient $M_{ij}$ in the equation for $X_i$. The support $G$ on $n$ labelled vertices specifies the allowed off-diagonal entries. Every diagonal is free, and allowed entries may be zero. Write $\mathcal L_G$ for this space of real matrices.

We omit self-loops from graph descriptions. A \emph{simple graph} here is directed and allows at most one arrow per distinct pair. It may contain longer feedback cycles, but no \emph{reciprocal pair} $i\leftrightarrow j$. A \emph{tournament} has exactly one arrow per pair. We call a distinct pair with neither arrow a \emph{hole}. The skeleton records adjacency alone. For fixed $C$ put
\begin{equation}\label{model}
 L_S(M)=MS+SM\T,\qquad
 \M_G(C)=\{S\succ0:L_S(M)=-C,\ M\in\mathcal L_G\}.
\end{equation}
Two graphs are \emph{equivalent} at $C$ if their sets $\M_G(C)$ coincide. For a specified graph and a single observed $S$, the \emph{fibre} is the set of drifts in $\mathcal L_G$ that yield $S$. In \eqref{pair} each graph has a one-element fibre, yet the graphs are equivalent. We call a property \emph{generic} if it holds outside a proper algebraic subset of the stable parameters, with a real analytic exception for time lags in Section~\ref{timeobs}.

\paragraph{Prior work and outline.}
Dettling et al.~\cite{det} proved drift uniqueness on each fixed simple support. Am\'endola et al.~\cite[Sections 4--5]{abhm} characterized equality across directed acyclic graphs (DAGs) under diagonal noise by four-vertex restrictions and structured reversals.

Their Problems 5.6 and 5.1 ask how to recognize equivalence beyond the acyclic setting and how often ambiguity occurs. Four questions organize our results.
\begin{enumerate}
\item \textbf{Which arrows can change?} Sections~2 and~3 classify simple graphs at fixed positive definite noise. The proof first constructs all proposed changes and then uses missing edges to rule out every other change.
\item \textbf{How common is ambiguity?} Section~\ref{count} compares uniform labelled DAGs at diagonal noise with uniform labelled simple digraphs at arbitrary noise. The probability of ambiguity tends to zero in both ensembles. In the second, rare large classes make the mean class size of a random graph grow exponentially in the number of pairs.
\item \textbf{What if both directions are allowed?} Section~\ref{rank} fixes the support and computes the generic dimension of the compatible drifts. An exact randomized test avoids enumerating signed walks.
\item \textbf{Which observation would distinguish the drifts in \eqref{pair}?} Sections~\ref{design} and~\ref{measure} compare a reference variable with a single lagged or filtered measurement.
\end{enumerate}

\begin{center}
\small
\begin{tabular}{@{}p{.20\linewidth}p{.33\linewidth}p{.37\linewidth}@{}}
\toprule
Question & Main results & Verification \\
\midrule
Equivalence & Theorem~\ref{main}, Proposition~\ref{local} & Lean for both directions. Conventional complexity bounds.\\
Frequency & Theorems~\ref{dag} and~\ref{simplemean} & Lean for DAGs given Robinson's theorem and for cyclic limits given finite counts.\\
Drift fibre & Theorems~\ref{weighted} and~\ref{random} & Lean for algebra and sampling. Conventional walk expansion.\\
Measurements & Theorems~\ref{reference}--\ref{time} & Lean for reference designs and the filter. See Appendix~\ref{formal} for scope.\\
\bottomrule
\end{tabular}
\end{center}
\section{The block theorem}
\begin{definition}\label{block}
Let $K$ induce a nonempty tournament. Separate the other vertices into parents $P$, downstream children $D$ and outsiders $O$. We call $K$ \emph{admissible} at $C$ if the following conditions hold. Every parent points to every vertex of $K$, and every vertex of $K$ points to every child. All shortcuts $P\to D$ must also be present. Outsiders are nonadjacent to $P\cup K$. Between $O$ and $D$ any subset of the arrows $O\to D$ is allowed, with none in reverse. The noise must satisfy
\begin{equation}\label{cut}
 C_{O,P\cup K}=0.
\end{equation}
The three other parts can be empty and their internal orientations are unrestricted within the simple graph.
\end{definition}
\begin{theorem}[Equivalence]\label{main}
For every fixed $C\succ0$, two simple graphs have the same model if and only if they are connected by reorientations inside admissible tournaments. Any differing arrow may be reversed first. In fact one can find all maximal admissible blocks of size at least two in the first graph in $O(n^3)$ time and $O(n^2)$ space. These \emph{canonical blocks} are vertex-disjoint. Equality holds precisely for the same skeleton with arbitrary changes internal to these blocks.
\end{theorem}
\paragraph{Idea of the proof.} The construction changes the drift by a matrix whose product with $S$ is skew. For necessity, a missing edge supplies a scalar constraint. Applying it on induced subgraphs pins down the directions around a disputed edge.
\paragraph{Scope.} The Lean theorem \texttt{model\_classification} proves both directions using cores in the first graph. The theorem \texttt{disjoint\_cores} separates the maximal cores. The time and storage bounds use the adjacency-array model and are proved here on paper.
For a fixed graph, each additional nonzero noise correlation can rule out a block through \eqref{cut}. If all previous nonzeros remain, equivalence classes can only split. At a dense $C$ (no off-diagonal zeros), \eqref{cut} forces $O=\varnothing$, so every reversible edge joins two vertices adjacent to all others. Any move that works at this dense $C$ therefore works at \emph{every} SPD $C$. Thus a single dense choice tests whether two graphs are equivalent for all noise covariances.
\begin{figure}[ht]
\centering
\begin{tikzpicture}
\node[pt] (p) at (0,0) {$P$};\node[hi] (k) at (1.65,0) {$K$};
\node[pt] (d) at (3.3,0) {$D$};\node[pt] (o) at (3.3,-1.35) {$O$};
\draw[->](p)--(k);\draw[->](k)--(d);\draw[->](p) to[bend left=36] (d);
\draw[->,dashed](o)--(d);
\node[font=\small] at (1.15,-1.35) {$C_{O,P\cup K}=0$};
\draw[thin,gray] (4.45,-1.8)--(4.45,1);
\foreach \i in {0,...,3}{\node[pt] (n\i) at (5.5+1.35*\i,0) {$\i$};}
\foreach \i/\j in {0/1,1/2,2/3}{\draw[->](n\i)--(n\j);}
\draw[sea,rounded corners] (5,-.55) rectangle (7.35,.55);
\node[pt] (r) at (8.2,-1.35) {$o$};\draw[sea,densely dotted,very thick] (n2)--(r);
\node[font=\small] at (6.15,-1.35) {free prefix};
\end{tikzpicture}
\caption{Left, solid arrows denote complete directions and the dashed arrow an arbitrary subset. Right, the order $0,1,2,3$ includes all forward arrows, with $0\to2$, $0\to3$ and $1\to3$ omitted from the drawing. The dotted contact $C_{o2}\ne0$ excludes 2 and hence its child 3 from $P\cup K$. Only $\{0,1\}$ remains free.}\label{fig:block}
\end{figure}

\subsection{Algebra, sufficiency and restriction}
A solution of \eqref{model} is Hurwitz (all eigenvalues have negative real parts), since $S^{-1/2}MS^{1/2}$ has negative definite symmetric part. Conversely
$S=\int_0^\infty e^{tM}Ce^{tM\T}\,dt$ is SPD for Hurwitz $M$ and solves the equation by differentiation. Uniqueness follows by applying the same decay to $e^{tM}Ye^{tM\T}$ for a homogeneous solution $Y$. Thus $S$ is rational in the allowed parameters by linear solution on symmetric matrices. The fibre is a translate of $\ker L_S|_{\mathcal L_G}$.

\begin{lemma}\label{unique}
On simple support $L_S$ is injective for every SPD $S$. A tournament has a unique solution analytic in $S$ for any symmetric right side.
\end{lemma}
\paragraph{Scope.} Lean proves injectivity, tournament recovery and analytic dependence in \texttt{Algebra} and \texttt{AlgebraAnalytic}. The determinant formula explains rationality.
\begin{proof}
If $L_S(H)=0$, then $S^{-1/2}HS^{1/2}$ is skew. Thus $\tr(H^2)$ is minus its squared Frobenius norm, whereas simplicity gives $\tr(H^2)=\sum H_{ii}^2$. This forces $H=0$. A tournament has $n(n+1)/2$ entries, so the inverse exists and is rational without SPD poles.
\end{proof}
Thus every tournament realizes the entire SPD cone. To test a simple graph $G$ at $S$, fill each hole with either arrow and solve on the resulting tournament. The unique solution belongs to $\mathcal L_G$ precisely when every added coefficient vanishes.
\begin{lemma}[Directed split]\label{split}
For $M=\left(\begin{smallmatrix}A&0\\F&B\end{smallmatrix}\right)$ and
$S=\left(\begin{smallmatrix}U&V\\V\T&W\end{smallmatrix}\right)$ put $R=V\T U^{-1}$ and $Z=W-RV$. Then \eqref{model} is equivalent to
\begin{align*}
 AU+UA\T&=-C_{11},& F&=(-C_{21}-BV\T-V\T A\T)U^{-1},\\
 BZ+ZB\T&=-[-R\ I]C[-R\ I]\T,
\end{align*}
with the computed $F$ subject to all prescribed zeros.
\end{lemma}
\paragraph{Scope.} This block calculation is conventional. The Lean proof of sufficiency uses the direct correction below.
\begin{proof}
The first two equations are the upper diagonal and lower cross blocks. Congruence by the row $[-R\ I]$ gives the last equation since $[-R\ I]S=[0\ Z]$. Together these recover the remaining block. Both $Z$ and the effective noise are SPD.
\end{proof}
\paragraph{Sufficiency in Theorem~\ref{main}.}
Set $A=P\cup K$. The two groups $A$ and $O$ are autonomous, so \eqref{cut} and the integral give $S_{AO}=0$. We will replace the drift on $K$ and adjust only arrows whose presence is guaranteed by Definition~\ref{block}.

Let $E$ restrict coordinates to $A$ and let $J$ restrict from $A$ to $K$. Put $B=J(ESE\T)^{-1}E$ and $Q=BE\T J\T$. Thus $Q$ is a positive definite principal submatrix of the upstream precision. By Lemma~\ref{unique}, the new tournament admits a drift block $N$ satisfying
\[
 NQ^{-1}+Q^{-1}N\T=M_{KK}Q^{-1}+Q^{-1}M_{KK}\T.
\]
Consequently $W=(N-M_{KK})Q^{-1}$ is skew. Take $\Delta=(BS)\T WB$. Since $\Delta S=(BS)\T W(BS)$ is skew, $M+\Delta$ gives the same covariance.

It remains to check the zeros. The identity $BSE\T=J$ gives $\Delta_{KK}=WQ=N-M_{KK}$ and zero rows on $P$. Rows on $O$ vanish by $S_{AO}=0$, and columns outside $A$ vanish by construction. The only other entries that can change correspond to $P\to K$ and $A\to D$, all allowed. The construction works in either direction.

\begin{lemma}[Induced inclusion]\label{restrict}
Inclusion of two simple models implies inclusion on each induced set $T$ at noise $C_{TT}$.
\end{lemma}
\paragraph{Scope.} The Lean theorem \texttt{induced\_models} only needs simplicity of the target graph.
\begin{proof}
Extend any first drift $A$ on $T$ by $-\epsilon^2 I$ on the remaining set $J$ with no cross drifts. If $U$ is its retained covariance, the other blocks are
\[
 S_{TJ}=(\epsilon^2 I-A)^{-1}C_{TJ},\qquad S_{JJ}=C_{JJ}/(2\epsilon^2).
\]
Scaling coordinates $J$ by $\epsilon>0$ transports both models by congruence of $S,C$ and diagonal similarity of drift. The scaled covariance tends to $\diag(U,C_{JJ}/2)$ and the noise to $\diag(C_{TT},0)$. Recover the rival on a fixed tournament completion. Lemma~\ref{unique} gives continuity even for the limiting right side. The prescribed zeros persist and the retained equation gives a stable rival on $T$. Stability of the full limiting drift is unnecessary.
\end{proof}
In particular equality fixes the skeleton. On two labels either arrow gives every SPD covariance, while for a hole the variances fix the diagonal drifts and therefore the cross entry.

\section{How a hole detects a reversal}
We now prove necessity in Theorem~\ref{main}. Suppose two equivalent graphs disagree on an arrow. Lemma~\ref{restrict} lets us look for a contradiction on a smaller set of vertices. The useful configuration has just one hole $\{x,y\}$. We observe $S_{xy}$ and retain its Lyapunov equation, but neither $M_{xy}$ nor $M_{yx}$ is available to satisfy it. The other observations then constrain what value $S_{xy}$ can take.

\subsection{Two free cross columns}
Let $T$ be a tournament core and $x,y$ nonadjacent witnesses each adjacent to all of $T$. For any $U\succ0$ prescribe
\[
 S=\begin{pmatrix}U&Z\\Z\T&W(h)\end{pmatrix},\quad
 Z=[tu,\ sv],\qquad W(h)=\begin{pmatrix}1&h\\h&1\end{pmatrix}.
\]
Write $\lambda_i=C_{ii}/2$ for $i=x,y$.
Here $u$ and $v$ vary independently. We hold the core covariance and the two witness variances fixed and ask how the hole entry $h=S_{xy}$ responds to the cross columns.
\begin{lemma}[Realizing two columns]\label{chart}
Fix $u,v$ and put $Z=t[u,v]$. Multiply coordinate $y$ of the driving noise by $t$, multiplying its row and column in $C$ by $t$. There are realized covariances of the displayed form with $t>0$ and $(t,h)$ arbitrarily close to $(0,0)$. For equivalent graphs the same choices work in both models.
\end{lemma}
\paragraph{Scope.} The Lean theorem \texttt{chart\_frequent} gives arbitrarily close realizations. It requires neither a differentiable choice of $h$ nor a positive definite limit for the noise.
\begin{proof}
Temporarily add $y\to x$ to complete the tournament. Write $f(t,h)$ for its recovered coefficient $M_{xy}$. Near $(0,0)$ the prescribed covariance is positive definite and $f$ is continuous, even at singular limiting noise. At $t=0$ the witness equations give $M_{yy}=0$, $M_{xx}+hf=-\lambda_x$ and $f+hM_{xx}=0$. Hence
\[
 f(0,h)=\frac{\lambda_x h}{1-h^2}.
\]
For any sufficiently small $r>0$, the signs at $h=-r,r$ persist for all sufficiently small positive $t$. Between them $f$ vanishes, which removes the added arrow. The final claim follows from invertible diagonal scaling as in Lemma~\ref{restrict}.
\end{proof}
The two directions $u,v$ are arbitrary even though we use a single scale $t$. In what follows we take limits along these realized covariances. We never assume equivalence at singular noise.

\begin{lemma}[Path]\label{path}
A three-vertex path has four distinct orientation models for every SPD noise.
\end{lemma}
\paragraph{Scope.} Lean verifies the obstruction and the resulting condition \texttt{reversal\_twins}.
\begin{proof}
Let $z$ be the center and let $\alpha,\beta$ indicate $z\to x,z\to y$. Label the leaves so that $\alpha$ differs across the proposed comparison. Normalize the three noise diagonals to 2 by diagonal scaling. Apply Lemma~\ref{chart} with $U=1$, $u=1$ and $v=\pm1$. Write $c=C_{zx}$ and $d=C_{zy}$ before scaling $y$ by $t$. For $w_i=M_{iz}$ the witness equations give
\[
 (1+t^2)h=t C_{xy}+t\{w_x(v-h)+w_y(1-hv)\}.
\]
If the models agree, the braces agree for each common observation. At the limit $w_x\to-\alpha c$ and $w_y\to0$, by continuity of tournament recovery at the identity. This separates the choices when $c\ne0$.

If $c=0$, the limiting drift in order $z,x,y$ is $\diag(-1,-1,0)$. When $\alpha=1$, $M_{zx}=0$ and the $zx$ equation gives $w_x=-t(M_{zz}+M_{xx})-h M_{zy}$. When $\beta=1$, $M_{zy}=0$ and the $zy$ equation gives $w_y=-td-tv(M_{zz}+M_{yy})-h M_{zx}$. Both $M_{zx},M_{zy}$ tend to zero, and the displayed hole equation gives $h=O(t)$. Thus
\[
 w_x/t\to2\alpha,\qquad w_y/t\to\beta(v-d).
\]
Divide the braces by $t$ and take limits. Subtracting the result for $v=-1$ from that for $v=1$ recovers $2(2\alpha+\beta)$, which distinguishes all four choices.
\end{proof}
If a third vertex touches just one endpoint of a reversed arrow, the three vertices induce a path, contradicting Lemma~\ref{path}. Thus the endpoints are \emph{true twins}. Their closed neighborhoods in the skeleton coincide, where $N[a]$ includes $a$ itself. Each twin class induces a tournament, and arrows between classes agree.
\begin{lemma}[Witness identity]\label{witness}
Suppose the exterior orientations agree and the two models are equal. Let $H(U)$ be the difference of the two tournament drifts on $T$ at $U,C_{TT}$. For $P\subseteq T$ let $D_P$ be $U_{PP}^{-1}$ embedded by zeros, with $D_\varnothing=0$. If $P_x,P_y$ are the core parents of the witnesses, then for every $U\succ0$,
\begin{equation}\label{identity}
 H\T D_{P_x}+D_{P_y}H=0.
\end{equation}
\end{lemma}
\paragraph{Scope.} Lean proves the identity in \texttt{witness\_identity} under one-sided model inclusion. The two sets of parents need not coincide.
\begin{proof}
Apply Lemma~\ref{chart} with $Z=tV$, $V=[u,v]$. Let $F$ be the difference between the recovered drifts. Its core block $F_{TT}$ tends to $H$ by the core equation and uniqueness. Write $R$ for $F$ with that block set to zero. Because exterior directions agree, $R$ is supported on the first simple graph. Expanding $L_S(F)=0$ gives the exact equation
\[
 L_S(R/t)=
 \begin{pmatrix}
 R_{T,\{x,y\}} V\T + V R_{T,\{x,y\}}\T & -F_{TT} V\\
 -V\T F_{TT}\T & 0
 \end{pmatrix}.
\]
Both drifts converge by tournament recovery. The right side therefore converges, and recovery on a completion of the first graph shows that $R/t$ converges to a matrix $K$. This step explains why no derivative of the selected hole entry is needed.

Write $b_i$ for the transpose of row $i$ of $K$ restricted to the core. The limiting upper right equation reads $K_{T,i}+Ub_i=-H V_i$, where $V_x=u,V_y=v$. On $P_i$ the first term is zero, and outside $P_i$ the vector $b_i$ is zero. Thus $b_x=-D_{P_x}Hu$ and $b_y=-D_{P_y}Hv$.
For the lower right block of $L_S(R/t)$, subtract $h/2$ times the sum of its two diagonal equations from its off-diagonal equation. This cancels both witness drifts. Divide by $t$ and take the limit to get $b_x\T v+b_y\T u=0$. Substitution gives \eqref{identity} because $u,v$ were arbitrary.
\end{proof}

The identity must hold as $U$ varies. Appendix~\ref{checks} gives a covariance where the mixed coefficient vanishes even though the models differ.

\paragraph{(i) A diamond.} On a flipped two-vertex core $H=\kappa J U^{-1}$ with $J$ the standard invertible skew matrix. The rational scalar $\kappa$ is generically nonzero since a common drift would be diagonal. Divide \eqref{identity} by $\kappa$ and extend by continuity. At $U=I$ the parent indicators for $y$ are those for $x$ with the two coordinates exchanged. Opposite singleton parents are impossible since for $P_x=\{1\},P_y=\{2\}$ the $(1,1)$ entry is $(JU^{-1})_{11}/U_{11}\ne0$ when $U_{12}\ne0$. Thus in this diamond both witnesses feed both endpoints or both receive from both.

\paragraph{(ii) A zero row.} For a general core, $P_x=\{z\}$ and $P_y=\varnothing$ or $\{z\}$ force $H\T e_z=0$. Indeed $ab\T+\delta ba\T=0$ with $b\ne0$ and $\delta=0,1$ forces $a=0$ by evaluation first along $b$ and then on arbitrary vectors.

\paragraph{(iii) A zero column.} Reverse all arrows between the core and the witnesses. Now $P_x=T\setminus\{z\}$ and $P_y$ is either $T$ or $T\setminus\{z\}$. This forces $He_z=0$. To see this put $q=U^{-1}e_z$. Block inversion gives $D_{T\setminus\{z\}}=U^{-1}-qq\T/q_z$. Cancel $H\T U^{-1}+U^{-1}H=0$ in \eqref{identity} and apply the same rank-one argument to obtain $H\T q=0$. This is equivalent to $He_z=0$.

\subsection{Propagation and isolated vertices}
Call an arrow \emph{common} if the two graphs agree on it and \emph{disputed} if they reverse it. The endpoints of a disputed arrow are each other's partners. A vertex can have several partners. The next lemma explains why a reversal can be detected far from the hole that forces a zero.
\begin{lemma}\label{propagate}
If row $z$ of $H(U)$ is identically zero, a common directed path cannot run from one endpoint of a disputed arrow to $z$ while avoiding the other endpoint of that arrow. A zero column excludes a common path from $z$ to such an endpoint.
\end{lemma}
\paragraph{Scope.} Lean proves the two implications in \texttt{row\_propagation} and \texttt{column\_propagation} for common paths avoiding the retained partner.
\begin{proof}
For a common arrow $t\to z$ put $U_{-z,z}=\eta w$, $U_{zz}=1$, keeping the remaining principal block arbitrary SPD. As $H_{tz}=0$, the $tz$ equation reads $\eta H_{t,-z}w=0$. Divide and let $\eta\to0$. At a block diagonal covariance the retained principal drift solves its own tournament equation even if the cross noise is nonzero. It is independent of $w$, so after deleting $z$ row $t$ vanishes identically. Iterate along a simple path. An endpoint with surviving partner cannot have an identically zero row, since restriction to the pair gives a generically invertible difference. For columns use the transposed difference at variable $U^{-1}$, with reversed zeros and the same restriction property. Only the homogeneous equation is transposed.
\end{proof}

\begin{lemma}\label{isolated}
Under equality on a tournament and a drift-isolated vertex $o$, $C_{vo}=0$ for every vertex $v$ reaching a disputed endpoint in the first tournament, including the endpoints.
\end{lemma}
\paragraph{Scope.} The Lean theorem \texttt{isolated\_contact} applies to an induced tournament and all ancestors inside it.
\begin{proof}
For core drift $A$ at $U$, noise column $c=C_{To}$ and any reference decay $\lambda>0$, the cross covariance is $(\lambda I-A)^{-1}c$. The variance fixes $\lambda$ on the rival. Subtraction gives $H(U)(\lambda I-A)^{-1}c=0$. Multiplying by $\lambda$ and passing to infinity yields $H(U)c=0$. Restriction to a disputed pair and $o$ proves the endpoint assertion by invertibility on the pair.

Otherwise choose a shortest path from any nonzero contact to any disputed endpoint. Retain the path, its terminal partner and $o$. No interior vertex is disputed and the start cannot be disputed. Every path arrow is common and the partner lies off the path. All retained contacts except the first vanish by minimality and the endpoint assertion. Induced equality now forces a zero column at the start, contradicting Lemma~\ref{propagate}.
\end{proof}

\begin{lemma}[Pendant]\label{paw}
Suppose $o$ touches a tournament only at $c$, with common exterior arrow. If $o\to c$ and $C_{To}=\gamma e_c$, equality forces column $c$ of $H$ to vanish. On a triangle with only $ab$ changed and third vertex $c$, the only possible pattern is $a,b,o\to c$.
\end{lemma}
\paragraph{Scope.} Lean proves both pendant exclusions in \texttt{AlgebraSink} and uses them in \texttt{AssemblyPendant}.
\begin{proof}
For $o\to c$, fix a core drift $A$ at $U$ in isolation. Set the reference variance $s=C_{oo}/(2\lambda)$ and choose loading $\ell$ with $\ell s+\gamma=\eta$. The cross covariance is $\eta(\lambda I-A)^{-1}e_c$. As $\eta\to0$ the core covariance tends to $U$ by the core equation. Subtract cross equations, project off $c$, divide by $\eta$ and take the limit. By continuous recovery $H(U)(\lambda I-A)^{-1}e_c$ lies on the $c$ axis. Multiplying by $\lambda$ and letting it grow makes $He_c$ a real multiple of $e_c$, necessarily zero by skew similarity. On the triangle the noise hypothesis follows by deleting $c$ and using Lemma~\ref{isolated}. Column propagation excludes $c\to a,b$ individually.

For $c\to o$ on the triangle the core stays autonomous. The sink diagonal $-\lambda$ is fixed by Lemma~\ref{split}. Thus for every loading $\ell$,
\[
 H(\lambda I-A)^{-1}(\ell Ue_c+C_{To})\in\spn(Ue_c).
\]
Subtract two loadings and expand at infinity. Both $HUe_c$ and $HAUe_c$ belong to this line. The first vanishes by skew similarity. Hence row $c$ vanishes and neither endpoint feeds $c$ by propagation. Now $A\T e_c=A_{cc}e_c$, so $HAUe_c=-HC_{TT}e_c$. The image of $H$ is orthogonal to its kernel in the $U^{-1}$ inner product, forcing the second multiple to vanish too. Generically $H$ has rank two by restriction to the changed pair and skew similarity in dimension three. Its kernel line $\spn(Ue_c)$ cannot contain the fixed nonzero $C_{TT}e_c$ for an open set of $U$.
\end{proof}

\subsection{Assembly with simultaneous disagreements}
Fix a changed arrow $a\to b$. Write $R$ for its twin class, $W=N[a]\setminus R$ for the other neighbors and $O$ for the remaining labels. Every $x\in W$ either has a neighbor in $O$ or has a nonneighbor in $W$, else it belongs to $R$. In the first case the edge to $O$ is common because its endpoints differ in adjacency to $a$, so Lemma~\ref{paw} applies. In the second case use the diamond consequence of Lemma~\ref{witness}. Either way, $x$ is a parent of both endpoints or a child of both. Write $P_0,D_0$ for these two groups in $W$. Only children can touch $O$, with arrows from $O$. Nonadjacent neighbors have the same type. Each parent has a nonadjacent parent witness. Every child has either a nonadjacent child witness or a pendant from $O$. This reasoning holds for \emph{each} disagreement.

Take nonadjacent $x,y\in W$ and let $B\subseteq R$ consist of vertices receiving from both. By the diamond conclusion every changed partner of a member stays in $B$. If a changed endpoint in $B$ reaches $R\setminus B$, minimize the distance to the complement over all such endpoints. Retain the path to its first exit $z$, the starting partner and $x,y$. No interior vertex is disputed by minimality. The exit arrow is common by partner closure, which also prevents the partner from being the exit. Relabel so $z\to x$. The parent sets are $\{z\}$ and either $\{z\}$ or empty. The resulting zero row contradicts Lemma~\ref{propagate}.

For $B$ consisting of vertices feeding both, minimize distance from the complement to a disputed endpoint in $B$. The first vertex $z$ receives from at least one witness. Again the entrance is common, the partner is inside and no interior vertex is disputed. The reversed parent sets force a zero column at $z$. Lemma~\ref{propagate} excludes the entrance path because the terminal partner survives.

Finally if $o\to c$ with $o\in O$, $c\in D_0$, take $B=\{r\in R:r\to c\}$. Partner closure follows from Lemma~\ref{paw}. For a shortest entrance as above, prepend $c\to z$ and retain the path, partner and $o$. The partner cannot be $z$, an interior vertex or $c$. Every retained member of $R$ reaches a disputed endpoint in $R$. Applying Lemma~\ref{isolated} to $R,o$ \emph{before} adjoining $c$ gives zero noise contacts at all these members. Thus the incoming pendant hypothesis holds and its zero column contradicts the prepended path.

It follows that $P_0$ feeds every vertex reachable from either endpoint inside $R$, and every vertex reaching an endpoint feeds $D_0$. We also have $P_0\to D_0$ completely. Indeed, $p\in P_0$ and $c\in D_0$ must be adjacent because nonadjacent members of $W$ have the same type. If $c\to p$, choose a nonadjacent parent witness $p'$ of $p$. On $a,b,c,p,p'$ the sole hole is $pp'$. Neither parent can be a twin of $c$ since $c$ touches both. Only $ab$ changes. Lemma~\ref{witness} forces row $c$ zero despite $a\to c$.

A strongly connected component (SCC) is a maximal set of mutually reachable vertices. The SCCs of a tournament are totally ordered with all arrows forward, since opposite directions would merge components and the quotient is acyclic. In $R$ take the inclusive interval $K$ from the component of $a$ to that of $b$, with earlier part $L$ and later part $J$. Every vertex of $K\cup J$ is reachable from an endpoint and every vertex of $L\cup K$ reaches one. Thus $P=P_0\cup L$, $D=D_0\cup J$ satisfy all graph conditions of Definition~\ref{block}. Lemma~\ref{isolated} on $R,o$ for each $o\in O$ gives the required zeros against $L\cup K$. On $\{p,a,b\},o$ it gives the remaining zeros against $p\in P_0$. Hence \eqref{cut} holds. This proves that any disagreement may be flipped first. Repeating proves the move characterization.

\subsection{Computing the entire class}\label{algorithm}
For a single arrow $a\to b$ there is a direct way to find the smallest possible block. In the full graph take $A$ to be the ancestors of $b$ and $K$ the members of $A$ reachable from $a$, allowing paths of length zero. Take $O$ to be the nonneighbors of $a$ other than $a$ itself. Test Definition~\ref{block} with $P=A\setminus K$ and $D$ the remaining vertices.

To see why this works, suppose an admissible block $K'$ contains both endpoints. Its upstream set $A'=P'\cup K'$ contains $A$ by autonomy, and $P'\subseteq A$ by the arrows to $b$. A path from $a$ to $b$ cannot leave $K'$ and return, so $K\subseteq K'$. Within the tournament $K'$, vertices of $A\setminus K$ must feed $K$, since a reverse arrow would make them reachable from $a$. Likewise vertices of $K'\setminus A$ must receive from $A\cap K'$ or they could reach $b$. All other required directions follow from the original block, and the noise test only shrinks. This proves the single-arrow test.

\paragraph{Finding all blocks together.}
Group equal closed neighborhoods. Within each twin class $R$, order its SCCs. Give a component the set of its parents in $W$ as signature if this set is the same at all its vertices. Break at mixed components. Form maximal consecutive runs with the same signature. For each run of size at least two, use it as $K$ and determine $P,D$ by the directions at one representative. Test all graph conditions of Definition~\ref{block}. Discard failures. Discard also if $C_{O,P}\ne0$. Otherwise keep the prefix stopping \emph{before} the first component with a nonzero contact to $O$, or the whole run if none. Return prefixes of size at least two.

Indeed an admissible tournament consists of twins. Once a path exits into $D$ it cannot return, by the complete shortcuts and the prohibition on arrows from $D$ into $O$. Thus it consists of whole consecutive SCCs with a common signature. Enlarging a graph-admissible interval to its run preserves the graph conditions. Earlier additions were parents and later additions children, with uniform exterior directions by signature and component order. The remaining shortcuts and outsider restrictions are inherited. Conversely an interval of a passing run has the original parents plus all earlier components of the run as parents. Its noise test therefore covers the whole prefix through its last component. This proves the truncation rule, including the necessity of discarding an entire contacted SCC.

The returned blocks $K_i$ are disjoint. Every possible change lies in one, and any internal subset can be changed, since a move leaves all other disjoint blocks admissible (their exterior cross directions are unchanged). Hence the blocks are the nontrivial components of the graph of individually reversible pairs. The class size and shortest flip distance are respectively
\[
 2^f,\qquad f=\sum_i\binom{|K_i|}{2},\qquad
 \text{distance}=\#\{\text{disagreements}\}.
\]
Neighborhood comparisons, reachability closures and at most $n$ quadratic run tests cost $O(n^3)$ time and $O(n^2)$ storage with adjacency arrays and exact zero tests. Subsequent comparisons cost $O(n^2)$. This finishes Theorem~\ref{main}.

For DAGs with diagonal noise, four-vertex comparisons suffice~\cite{abhm}. With cycles, the cubic test must account for paths of arbitrary length. The following family shows why no fixed bound on the size of induced comparisons can work.
\begin{prop}[Unbounded locality]\label{local}
For each $n\ge5$ there is a pair distinguished at every SPD noise whose proper induced pairs agree at every SPD noise.
\end{prop}
\paragraph{Scope.} The Lean theorem \texttt{no\_bounded\_test} uses the same graph pair at every positive definite noise matrix for each fixed size. The separate five-label certificate is checked in \texttt{five\_separation}.
\begin{proof}
Take levels $\{a,b\},t_1,\dots,t_{n-5},z$. Orient consecutive levels forward, larger gaps backward. Add nonadjacent $x,y$ feeding all but $z$, with $z\to x,y$. Reverse only $ab$. The hole forces row $z$ zero despite the path from $a$. Removing one witness leaves tournaments and removing an endpoint erases the change. Removing $z$ makes all earlier levels a terminal tournament. Removing an intermediate level makes the levels before the gap a terminal tournament. In both cases all outside vertices feed the tournament, so $O$ is empty. Apply Lemma~\ref{restrict} for further deletions.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}
\foreach \i/\l in {0/{a,b},1/t_1,2/t_2,3/z}{\node[pt] (v\i) at (2*\i,0) {$\l$};}
\foreach \i/\j in {0/1,1/2,2/3}{\draw[->](v\i)--(v\j);}
\draw[->](v2) to[bend right=26] (v0);\draw[->](v3) to[bend left=25] (v1);
\draw[->](v3) to[bend right=43] (v0);
\node[hi] (x) at (2.8,-1.85) {$x,y$};
\foreach \i in {0,1,2}{\draw[->,sea](x)--(v\i);}
\draw[->,sea](v3)--(x);
\end{tikzpicture}
\caption{Seven-label obstruction. Each grouped arrow represents all indicated edges. The edge between $a$ and $b$ reverses. The pair $\{x,y\}$ is a hole. Only consecutive steps advance along the core.}\label{fig:path}
\end{figure}
For a concrete five-label separation, reverse all arrows except $ab$ in the five-label construction above. Thus $a,b$ feed $x,y$, both witnesses feed $z$, and $z$ feeds $a,b$. Only the edge between $a$ and $b$ differs across the two graphs. Take $a\to b$ in the first graph, order $x,y,a,b,z$, noise $I$, and drift $-I+E_{xa}+E_{ya}+E_{ba}+E_{bz}$, with $E$ denoting matrix units. Direct substitution gives
\[
 S=\tfrac14\begin{pmatrix}3&1&1&1&0\\1&3&1&1&0\\1&1&2&1&0\\1&1&1&4&1\\0&0&0&1&2\end{pmatrix}.
\]
For a quick check of positive definiteness put $N=M+I$. Direct multiplication gives $4S=I+(I+N)(I+N)\T$, the sum of a positive definite and a positive semidefinite matrix.

To check separation directly, list the 15 upper-triangular entries in lexicographic order without rescaling. The row vector
\[
 \scriptstyle(-246,2806,-984,-346,54,-246,-984,-346,54,410,328,-164,52,-52,13)
\]
has zero inner product with each of the 14 rival columns $L_S(E_{ij})$ (five diagonals and nine arrows). It must therefore vanish on every linear combination of those columns. Its inner product with $-I$ is 17, so no rival drift can solve the equation.
\section{How often is the graph determined?}\label{count}
Let $L$ be the number of graphs in the observed model class within the stated ensemble. Uniform graph sampling gives large classes proportionally greater weight. If there are $a$ graphs and $c$ classes, then $\E_{\rm graph}(1/L)=c/a$, whereas $\E_{\rm class}L=a/c$.

\subsection{Uniform labelled DAGs with diagonal noise}
Write $a_n$ for the number of labelled DAGs, $a_0=1$. Inclusion-exclusion over nonempty sets of sources gives
\[
 a_n=\sum_{j=1}^n(-1)^{j-1}\binom nj2^{j(n-j)}a_{n-j}.
\]
We use Robinson's asymptotic \cite{rob} in the normalization of \cite[p.~25:2]{rrw},
\[
 b_n=\frac{a_n}{n!\,2^{\binom n2}}\sim A B^n,\qquad
 A\simeq1.74106,\quad B\simeq0.67201.
\]
\begin{theorem}\label{dag}
Put $q_n=8AB^{-2}n4^{-n}$. For uniform labelled DAGs at diagonal noise,
\[
 \Pr(L>1)\sim q_n,\qquad
 \E_{\rm graph} L=1+q_n+o(q_n),\qquad
 \E_{\rm class} L=1+q_n/2+o(q_n).
\]
Conditional on ambiguity, $L=2$ with probability tending to one. The singleton proportion under uniform class sampling is $1-q_n/2+o(q_n)$.
\end{theorem}
\paragraph{Idea of the proof.} Mark an adjacent pair that can be reversed. Count marked graphs first, then control graphs counted more than once by deleting a marked vertex.
\paragraph{Scope.} Lean proves the exact count \texttt{dag\_marked\_sum} and all five limits in \texttt{dag\_class\_limits} for actual model classes at positive diagonal noise. Robinson's asymptotic is the sole external counting input.
\begin{proof}
The blocks are transitive tournaments. Any transitive replacement keeps acyclicity by the no-return property. For nontrivial block sizes $k_i$,
\[
 L=\prod_i k_i!,\qquad X=\sum_i(k_i-1)
\]
where $X$ counts consecutive pairs in the topological order of each canonical block. These pairs are precisely the admissible two-vertex subblocks. Consecutive pairs work by moving earlier vertices to the parents and later ones to the children. An intervening vertex prevents a nonconsecutive pair. Every admissible pair lies in a returned block. Thus ambiguity is $X>0$, $X=1$ gives $L=2$, and $L\le(X+1)!$ by $u!v!\le(u+v-1)!$ for positive integers (compare the factors after cancelling $u!$).

Mark the oriented edge of such a pair. The remaining $m=n-2$ labels split uniquely into parents, children and outsiders. The only optional cross arrows are from outsiders to children. All three internal DAGs can be chosen independently in a common topological ordering of the parts. Hence
\begin{equation}\label{marks}
 M_n=\sum_G X(G)=n(n-1)\sum_{p+d+o=m}
 \frac{m!}{p!d!o!}a_pa_da_o\,2^{do}.
\end{equation}
Dividing yields
\[
 \frac{M_n}{a_n}=\frac{2^{-2n+3}}{b_n}
 \sum_{p+d+o=m} b_pb_db_o\,2^{-p(m-p)}.
\]
After division of the sum by $B^m$, the $p=0$ convolution is $(m+1)A^2+o(m)$ since $b_j/B^j$ is bounded and tends to $A$ away from the two ends. The $p=m$ term is bounded and the rest total $O(m^2 2^{-(m-1)})$. Thus $\E X\sim q_n$.

To control the effect of large classes set $N_{n,r}=\#\{G:X\ge r\}$. Delete the head of a deterministically chosen marked edge, recording its label and the tail. The deleted vertex has the tail's orientations to all other vertices, so the encoding is injective. The surviving order in that block loses at most one adjacent mark and the other blocks retain theirs. Thus for $2\le r\le n-1$,
\[
 N_{n,r}\le n(n-1)N_{n-1,r-1}\le n^{2(r-1)}M_{n-r+1}.
\]
The first moment estimate gives $M_{j-1}/M_j\le K2^{-j}$ for an absolute $K$ and $j\ge3$. Consequently
\[
 \sum_{r=2}^{n-1}(r+1)!\frac{N_{n,r}}{M_n}
 \le\sum_{r=2}^{n-1}(r+1)!(Kn^2)^{r-1}2^{-(r-1)(2n-r+2)/2}=o(1)
\]
by comparison with a geometric sum of ratio $Kn^5 2^{-n/2}$ using $(r+1)!\le n^{3(r-1)}$. This bounds the contributions of $X\ge2$ to both $\E X$ and $\E L$ by $o(q_n)$. The $X=1$ contribution gives the asserted probability and graph mean. Finally $c_n/a_n=\E(1/L)=1-q_n/2+o(q_n)$. Invert this ratio for the class mean and divide the singleton graph proportion by it for the singleton class proportion.
\end{proof}
\begin{table}[ht]
\centering
\caption{Labelled DAG enumeration. The first three counts for $n=3,4,5$ agree with \cite[Table 1]{abhm}. Marks counts these subblocks over all graphs, $M_n=\sum_G X(G)$ in \eqref{marks}.}
\begin{tabular}{rrrrr}\toprule
$n$&Graphs&Classes&Singletons&Marks\\\midrule
2&3&2&1&2\\3&25&17&13&18\\4&543&461&423&204\\5&29,281&27,697&26,761&3,900\\\bottomrule
\end{tabular}
\end{table}
At $n=10,20,40,80$ the scaled moments $4^n\E X/n$ are about 25.89, 28.22, 29.53 and 30.19, approaching $8AB^{-2}\simeq30.84$.

\subsection{Uniform labelled simple graphs allowing cycles}
Choose each unordered pair independently and uniformly among absence and the two directions. Write $N=\binom n2$ and let $J_C$ count two-sets $K$ with $C_{K,V\setminus K}=0$.
\begin{theorem}\label{simplemean}
Uniformly over SPD noise patterns,
\[
 p_n=\Pr(L>1)\sim \tfrac23\,9^{-(n-2)}(2N+J_C),\qquad
 \E_{\rm graph}L\sim(4/3)^N.
\]
Conditional on ambiguity $L=2$ with probability tending to one, and $\E_{\rm class}L=1+p_n/2+o(p_n)$.
\end{theorem}
\paragraph{Idea of the proof.} Small blocks control the probability of ambiguity. Large tournaments control its contribution to the mean. These require separate estimates.
\paragraph{Scope.} The Lean theorem \texttt{cyclic\_graph\_mean} assumes the finite coding and tournament bounds derived here. The theorem \texttt{cyclic\_ambiguity} takes the finite event counts, overlap bounds and exceptional-set estimates as inputs.
\begin{proof}
For a specified $k$-set put $m=n-k$. Ignoring noise, the block conditions have probability
\[
 (2/3)^{\binom k2}3^{-km}
 \sum_{p+d+o=m}\frac{m!}{p!d!o!}3^{-p(d+o)}(2/3)^{do}.
\]
Indeed the $km$ incidences are fixed and only the outsider-child pairs have two choices among constrained exterior pairs. The sum is bounded and tends to 3. Each vertex outside a largest part pays at least $m/3$ penalties of factor at most $2/3$, giving upper bound $3(1+2(2/3)^{m/3})^m$. The three unmixed choices give the lower bound for $m>0$.

For $3\le k\le n/4$ the union bound is at most a constant times $\sum_{k\ge3}(n3^{-3n/4})^k=o(n^2 9^{-n})$. Above $n/4$ the tournament factor beats even $2^n$. For pairs the leading cases have all remaining vertices as parents, children or outsiders. Only the last requires a zero cut. Two overlapping pairs cannot both be unmixed for $n\ge4$. A fourth vertex forces the same type for both, then the triangle requires incompatible directions or an absent internal edge. Two specified disjoint pairs have joint unmixed probability $O(3^{-4(n-4)})$ by considering edges to the remaining labels. Summing these intersections is negligible. This proves the probability, conditional size and hence the class mean.

For the graph mean, complete tournaments alone give $(4/3)^N$. Include singleton leftovers in the canonical partition. For $h$ parts and $f$ flexible pairs there are at most $2^f3^{\binom h2}$ graphs per partition, since directions between parts are uniform or absent. Weight each by $2^f$. As $f\le\binom{n-h+1}2$, the contribution relative to complete tournaments at each $h\ge2$ is bounded by
\[
 h^n 3^{\binom h2}4^{-(h-1)(2n-h)/2}.
\]
For each fixed $h$ this decays exponentially since $h<4^{h-1}$. For all sufficiently large $h$, use $\binom h2\le(h-1)(2n-h)/2$ and $\log h=o(h)$ to bound it by $\exp(-c n(h-1))$ for some $c>0$. Summation finishes the proof.
\end{proof}
In both ensembles the probability of a singleton class tends to one. For DAGs the graph-weighted mean also tends to one. Here the rare event of a complete skeleton has probability $(2/3)^N$, and all $2^N$ tournaments belong to one class. Multiplying those two numbers already gives the leading term $(4/3)^N$ of the mean.
\section{Reciprocal interactions}\label{rank}
So far we have compared different graphs. Now fix a support $G$ and ask how many drifts on that same support can yield the observed $S$. Lemma~\ref{unique} gives uniqueness for a simple graph. With $r$ reciprocal pairs even a single nonzero kernel direction gives an entire line of compatible drifts.

Let $p$ count all allowed entries including loops. Write $A_G(S)$ for the $\binom{n+1}{2}\times p$ coefficient matrix of $L_S$ in upper-triangle coordinates. Halve both sides of each diagonal equation to remove the factor of two in $(L_S(M))_{ii}=2(MS)_{ii}$. Then the column for $j\to i$ contributes $S_{jk}$ in row $\{i,k\}$ for each $k$ and zero elsewhere.

Let $h_*$ be the largest rank over stable realizations. Since $S$ is rational in $M$, a minor attaining this rank stays nonzero outside a proper algebraic set. The generic fibre has dimension $p-h_*$. When $h_*=p$, linearity gives a unique drift at every such generic covariance.
\begin{prop}[Resolution]\label{bridge}
A resolution $B$ keeps one orientation of each reciprocal pair. The fibre dimension is at most $r$. It is generically $r$ exactly when each of the $r$ resolved arrows can be reversed individually in $B$ without changing its model. For $r=1$, generic uniqueness is equivalent to inequality of the two resolution models.
\end{prop}
\paragraph{Idea of the proof.} Each omitted arrow gives a coordinate on the kernel. Single reversals supply independent changes in those coordinates. The resulting lines of constant covariance force large minors to vanish identically.
\paragraph{Scope.} Lean proves the bound and both directions of the criterion in \texttt{resolution\_bound} and \texttt{resolution\_criterion}.
\begin{proof}
Fix a resolution $B$ and project a kernel element onto the $r$ omitted entries. If the projection is zero, the element is supported on $B$, hence zero by Lemma~\ref{unique}. This proves the bound. If $p-h_*=r$, every attained covariance has kernel dimension at least $r$, so the projection is onto at every such covariance. Subtract a kernel element to cancel the omitted entries of any compatible drift. Thus every resolution has the same model as $G$.

Conversely, suppose each single reversal preserves the model of $B$. Write the free drift coordinates as $(x,y)$, retained and omitted respectively. Choose an open box of stable base drifts $(x,0)$ on which every resolved arrow has nonzero coefficient. Such a box exists near $-I$. At the covariance of $(x,0)$, subtract the base drift from a compatible drift on the $i$th reversal. Only the $i$th omitted entry can be nonzero. It must be nonzero, since otherwise the rival would be supported on $B$ and uniqueness would force it to contain the removed arrow. Hence the kernel projects onto all of $\mathbb R^r$. For any $y$ we can choose $z$ so that the entire line
\[
 (x+t z,t y),\qquad t\in\mathbb R,
\]
has the base covariance, where the rank is $p-r$.

If $h_*>p-r$, clear denominators in a maximal minor that is nonzero somewhere, obtaining a nonzero polynomial $P$ vanishing on all these lines. Fix $y$ and put $Q(x,t)=P(x,t y)$. Then $Q(x,0)=0$ on the box, so its constant coefficient in $t$ vanishes identically. Divide by $t$. The quotient still vanishes along each line $(x+t z,t)$, even at zero by polynomial continuity. Repeating forces $Q=0$. Taking $t=1$ and varying $y$ contradicts the choice of $P$. For one reciprocal pair the dimension can only be zero or one, which gives the last assertion.
\end{proof}
Thus the cubic algorithm of Section~\ref{algorithm} on any one resolution tests whether the dimension reaches $r$. To distinguish intermediate dimensions we must determine which constraints on the reciprocal pairs are independent.

\subsection{A finite coefficient test}
Give every permitted entry, including every diagonal, a separate commuting variable in $X$. At $M=-I+2X$ the equation gives the local trek expansion (compare Hansen~\cite{hansen})
\begin{equation}\label{series}
 S=C/2+XS+SX\T
 =\tfrac12\sum_{a,b\ge0}\binom{a+b}{a}X^a C(X\T)^b.
\end{equation}
Indeed left and right multiplication commute and the series converges near zero. A label for $S_{jk}$ consists of walks from $u,v$ to $j,k$ respectively, weighted by $C_{uv}/2$, and an interleaving preserving the order on each leg. Choosing which $a$ of the $a+b$ steps belong to the first walk accounts for the binomial coefficient in \eqref{series}. Walks may repeat edges. The cost is total length and the monomial records the multiset of directed arrows used. Empty legs are allowed. Let $T_C$ count unordered pairs, including loops, admitting such a label of nonzero weight. This is an upper bound on the number of nonzero covariance coordinates, since contributions can cancel.

\begin{theorem}[Weighted rule]\label{weighted}
Choose $h$ ordered distinct columns and $h$ ordered distinct rows. Match columns to rows bijectively. An arrow $j\to i$ must match $\{i,k\}$ and receives a label for $S_{jk}$. Sum products of weights times permutation signs separately for each total multiset. The largest $h$ with a nonzero sum for some lists and total cost at most $h(T_C-1)$ is $h_*$. The empty minor has value one.
\end{theorem}
\paragraph{Idea of the proof.} The coefficient of a monomial collects all walks using each allowed entry the prescribed number of times. The determinant signs can cancel. Bounding the numerator degree makes it possible to stop the expansion.
\paragraph{Scope.} Lean proves \texttt{weighted\_rank} for the equivalent truncated matrix expansion. The identification of its monomials with the individual labelled walks is given here.
\begin{proof}
The sums are exactly the determinant coefficients by \eqref{series}. Each term has $h$ factors, so zero-cost labels do not give infinite sums at fixed degree. The symmetric coordinate space supported on the $T_C$ pairs contains $C$ and is invariant under $Y\mapsto XY+YX\T$ by extending a walk. The equation restricted to it has an affine matrix with identity constant term. Its adjugate gives a common denominator $q$ with $q(0)=1$ and numerator degrees at most $T_C-1$ for $S$. The minor has denominator $q^h$ and numerator degree at most $h(T_C-1)$. Division by this unit preserves the first nonzero degree. A nonzero rational minor cannot vanish throughout the real stable neighborhood. Conversely a zero numerator there is an identity on the stable domain.
\end{proof}
With correlated noise even the constant term can identify a reciprocal pair. For $1\leftrightarrow2$ and isolated 3, take $C=2I+E_{13}+E_{31}$. At $S=C/2$ the isolated cross equation annihilates the first column of a homogeneous core difference. A nonzero two-dimensional difference is invertible, hence rank is already five. No zero-pattern assertion for intermediate reciprocal rank is needed.

\subsection{Disjoint paths and cancellation for diagonal noise}
Scale coordinates to make $C=2I$. Now $T=T_C$ counts pairs sharing a common ancestor. To keep track of the constraints left after solving on a resolution, build an auxiliary directed graph.

\begin{itemize}
\item Each of the $r$ omitted reverse arrows has a \emph{source}. Each occupied unordered pair, including a diagonal pair, has a \emph{pivot} carrying its resolution arrow. There are $b=p-r$ pivots. Holes whose endpoints share an ancestor are \emph{sinks}.
\item A step using $j\to i$ goes to the pair $\{i,k\}$ and carries a label for $S_{jk}$ of positive cost. Only the walks in the label contribute factors to its monomial. Using $j\to i$ adds no extra factor $X_{ij}$. From a pivot use its own arrow with sign $-1$.
\item At a source, subtraction of the opposite pivot column cancels the constant term. Use the omitted arrow with sign $+1$ or its opposite with sign $-1$.
\end{itemize}
Disjoint paths below must avoid sharing auxiliary vertices. The walks in their labels may revisit vertices and edges of the original graph.
\begin{cor}[Signed linkage]\label{signed}
Choose $d$ ordered distinct sources and $d$ ordered distinct holes. Match them by vertex-disjoint simple paths with internal pivots. Include any collection of disjoint simple cycles on unused pivots, including self-cycles, each counted once up to rotation. Multiply step signs by the matching sign and by $(-1)$ per cycle. Group by total multiset up to cost $(b+d)(T-1)$. If $d_*$ is the greatest $d$ with a surviving sum for some choice, default zero, the generic dimension is $r-d_*$. Thus identification holds exactly when $d_*=r$.
\end{cor}
\paragraph{Scope.} The cancellation argument and the examples following it are conventional.
\begin{proof}
Subtract each source's opposite pivot column. On pivot rows followed by holes the matrix becomes
\[
 \begin{pmatrix}I+A&B'\\C'&D'\end{pmatrix},\qquad
 R=D'-C'(I+A)^{-1}B',
\]
with perturbation blocks zero at zero. Rank over the rational function field is $b+\rank R$. Border the pivot submatrix with the chosen rows and columns. Its determinant equals $\det(I+A)$ times the corresponding minor of $R$. Expand the permutation, separating idle identities. Identifying the ordered holes with the ordered sources closes the matching. Each inserted path pivot changes parity and each separate $q$-cycle contributes $(-1)^{q-1}$. The negative departing pivot steps and the extra cycle sign give precisely these factors. The two source signs implement subtraction. Before splitting the idle terms every entry is linear in full $S$, so the numerator argument of Theorem~\ref{weighted} applies with $h=b+d$.
\end{proof}

A cut limiting disjoint paths bounds $d_*$ from above. At minimum linkage cost no optional cycle fits, and a multiset with only one sign certifies rank gain. But mere existence of paths can overcount. In the four-label example of \cite[Corollary 38 and Example 40]{det}, relabel the reciprocal parents $0,1$ and their shared children $2,3$. Resolve $0\to1$. The routes to hole $\{2,3\}$ through pivots $\{0,2\}$ and $\{1,3\}$ contribute $-X_{21}X_{30}$ and $+X_{21}X_{30}$. All orders cancel by Proposition~\ref{bridge} since the parents are an admissible block. Replace the arrows into 3 by $3\to0,1$. The two shortest routes now give $X_{20}X_{13}-X_{21}X_{03}$, a nonzero quadratic signal.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.17cm,y=1.27cm,>=Stealth,shorten >=1pt,shorten <=1pt]
\node[hi](a) at (0,0) {$0$};
\foreach \i/\x/\y in {1/-1.3/0,2/0/1.1,3/0/-1.1}{\node[pt](b\i) at (\x,\y) {$\i$};\draw[<->](a)--(b\i);}
\node[pt](s) at (1.5,0) {$s$};\draw[->](a)--(s);
\foreach \i/\x/\y in {0/6/0,1/4.6/.95,2/3.6/0,3/4.6/-.95}{\node[pt](c\i) at (\x,\y) {$\i$};}
\foreach \i/\j in {0/1,0/3,1/2,1/3,2/3}{\draw[<->](c\i)--(c\j);}
\draw[{Stealth[length=3mm,width=2mm]}-{Stealth[length=3mm,width=2mm]},shorten >=2pt,shorten <=2pt] (c2.east)--(c0.west);
\node[pt](q) at (7.5,0) {$s$};\draw[->](c0)--(q);
\end{tikzpicture}
\caption{With a single child of 0, the reciprocal star has generic dimension zero. Completing its four-vertex core leaves dimension three. Each edge with an arrowhead at both ends represents a reciprocal pair.}
\end{figure}

\paragraph{Overlapping pairs.}
Garcez Vicente and Salehkaleybar \cite[Theorem 1]{gs} give a sufficient condition using vertex-disjoint reciprocal pairs and distinct outside witnesses adjacent to just one endpoint each. For a star $0\leftrightarrow i$, $1\le i\le r$, with just $0\to s$ added, the pairs overlap. Resolve toward 0. For the holes $\{i,s\}$ and sources $0\to i$, the linear part of the transfer matrix is $X_{s0}I_r$. Only the source pointing to $i$ can reach $\{i,s\}$ directly. The opposite arrows point to 0, and every detour through a pivot costs at least two. Thus one child suffices for every $r$.

\paragraph{Complete reciprocal core.}
For a complete reciprocal core of size $k$ and $m$ separate sinks each with one prescribed parent, the generic dimension is
$\binom{\max(k-m,0)}2$ even with repeated parents. In Lemma~\ref{split} the diagonal sink drift is fixed by the diagonal Schur equations. For a core difference $H$, $Q=U^{-1}H$ is skew and the cross change is $V\T Q$. These conditions suffice. Each column $v$ of $V$ with parent $i$ requires $Qv$ supported at $i$. Generically $v_i\ne0$ by diagonal core specialization. Skewness forces $Qv=0$, leaving all alternating forms on the quotient by the columns of $V$.

For the generic column rank choose one symmetric negative definite $A$ with simple spectrum and no zero eigenvector coordinates, possible by small orthogonal rotations. Then $U=-A^{-1}$. With unit loading the column $(\lambda I-A)^{-1}Ue_i$ spans the core as $\lambda>0$ varies, since any annihilating functional has zero residue at every simple pole and vanishes on every eigenvector. Choose independent rates successively until rank $\min(k,m)$ is attained. Rationality gives the claim.

\paragraph{Simultaneous losses.}
Take sources, middle vertices and sinks of sizes $a,c,b$ with every nonloop arrow whose tail is a source or head a sink, and no others. Both outer groups are complete reciprocal. In every resolution they form independently admissible blocks. Hence all transfer minors of positive size vanish and the dimension is $\binom a2+\binom b2$ by Proposition~\ref{bridge}. At $(a,c,b)=(2,2,2)$ and $(2,3,2)$ this is two even though the global parameter excess is respectively one and minus one. Appendix~\ref{checks} shows why counting one supported ambiguity at a time misses a dimension in both examples.

\newpage\subsection{An exact randomized evaluation}
Sampling stable drifts as in \cite{det} avoids enumerating all signed labels. The degree bound in Theorem~\ref{weighted} gives an explicit probability of underestimating the rank on a finite grid.
\begin{theorem}\label{random}
Put $D=\min(p,T_C)(T_C-1)$. For integer $L>D$ draw each allowed $X_{ij}$ independently and uniformly from $\{0,\ldots,L-1\}/(4nL)$. At $M=-I+2X$ compute $S$ and the exact rank. The maximum $\widehat h$ of $k$ independent trials satisfies
\[
 \widehat h\le h_*,\qquad \Pr(\widehat h<h_*)\le(D/L)^k,\qquad
 \tfrac13\lambda_{\min}(C)I\preceq S\preceq\lambda_{\max}(C)I.
\]
\end{theorem}
\paragraph{Idea of the proof.} A trial fails only if a nonzero polynomial vanishes at the sampled entries. A small sampling box keeps the covariance positive definite throughout the test.
\paragraph{Scope.} Lean verifies \texttt{trial\_bound}, including both covariance inequalities, for exact arithmetic. The maximum exists by \texttt{graphRanks\_max}.
\begin{proof}
Since $\|2X\|_2\le\|2X\|_F<1/2$, the symmetric part of $M$ lies between $-3I/2$ and $-I/2$. Differentiating $\|e^{tM\T}v\|^2$ bounds it between $e^{-3t}\|v\|^2$ and $e^{-t}\|v\|^2$. Integrate to obtain the display. No denominator vanishes on the grid. Fix one nonzero maximal minor, whose numerator has degree at most $D$ by Theorem~\ref{weighted}. A nonzero polynomial of total degree $D$ vanishes with probability at most $D/L$. Indeed for last-variable degree $j$, the leading coefficient fails with probability at most $(D-j)/L$ by induction, and otherwise at most $j$ last values are roots. Independence gives the result.
\end{proof}
A power of two $L\ge\max(2,2D)$ gives error at most $2^{-k}$. For rational $C$, dense elimination takes $O(n^6)$ arithmetic operations per trial. Fraction-free elimination after clearing denominators has polynomial bit complexity by determinant size bounds on minors. For arbitrary real inputs exact arithmetic is assumed. The covariance bound does not control conditioning of the rank test. Full column rank certifies generic recovery. Deficient samples alone cannot certify failure.

\paragraph{Which coefficients are identifiable?}
Even a positive-dimensional fibre can fix individual entries. For an observed compatible covariance, deleting a column drops rank exactly when the corresponding coordinate is unique, by the kernel criterion. Use the same $S$ throughout. More generally a functional $a$ is determined precisely when $A_G(S)\T w=a$ is soluble, in which case pair $w$ with the right-hand side after halving its diagonal entries. Simultaneous generic tests require joint error control.
\section{What extra information separates orientations?}\label{design}
Return to the two drifts in \eqref{pair}. Their stationary covariances agree. We can look for a difference either by observing a third variable that shares some driving noise or by measuring how one projection of the system covaries with its own past. We now allow the simple support itself to be unknown.

In both designs, recovering $M$ identifies its active arrows. A larger support may permit additional coefficients that happen to be zero. The same $M$ belongs to all such supports, so observations cannot reveal which unused arrows were allowed.

\subsection{An isolated reference}
Adjoin an observed label $o$ with scalar decay $\lambda>0$ and no drift edges in either direction with other labels. Its diffusion column $c$ and diagonal $q$ must satisfy $c\T C^{-1}c<q$ by the Schur complement. Any support of $c$ is feasible by scaling. Call a nonzero entry a contact. The variance determines the decay.

\begin{theorem}\label{reference}
For $n\ge2$, this reference separates the models of all distinct simple graphs exactly when there are at least $n-1$ contacts. Under this condition the original drift is generically determined among all simple supports, for each fixed positive reference decay.
\end{theorem}
\paragraph{Idea of the proof.} A reversal has two endpoints. Contact at either one obstructs the reversal in a three-label restriction.
\paragraph{Scope.} Lean proves \texttt{reference\_threshold} and \texttt{fixed\_decay\_generic}. The latter uses a single nonzero polynomial in the free entries on the original labels. All competitors keep the reference isolated.
\begin{proof}
Both endpoints of a changed arrow must have zero contact by Lemma~\ref{isolated} on the induced triple. Conversely two uncontacted vertices can form a source pair feeding every remaining original vertex. The pair is admissible with outsider $o$.

For generic recovery, suppose a competitor fits every covariance at a fixed reference decay $\lambda>0$. Then it fits every covariance at every decay $\mu>0$. Indeed, multiply the true drift at $\mu$ by $\lambda/\mu$ and its covariance by $\mu/\lambda$. The noise is unchanged. Fit the competitor at $\lambda$ and undo the scaling. Thus unrestricted model inclusion follows, and Lemma~\ref{restrict} applies.

If the competitor omits a permitted arrow, retain just its two endpoints and the reference. The two-label skeleton must contain that edge by induced inclusion. The competitor must therefore reverse it. Lemma~\ref{isolated} now forces both contacts to vanish, contrary to the hypothesis. Thus every competitor omitting an arrow fails at some covariance at the prescribed decay. Complete it to a tournament on all labels. By Lemma~\ref{unique}, the entries that must vanish in this completion are rational functions of the original free drift entries. At least one numerator is a nonzero polynomial. Multiply one such numerator for each failing competitor. Away from its zero set only supports containing the true graph can fit, and injectivity on each such support gives the true drift.
\end{proof}

\begin{theorem}[Two design objectives]\label{adapt}
Fix a simple graph and its nontrivial canonical blocks. Partially order these blocks by setting $K\prec L$ when every vertex of $K$ points to every vertex of $L$. Several upstream blocks can be minimal. For each minimal block $K$ write $P_K$ for its external parents.
\begin{enumerate}
\item The minimum number of contacts making the given graph alone distinguishable from all its rivals is the number of minimal blocks.
\item The minimum separating \emph{every two members} of its original class is the sum over minimal blocks of $1$ if $P_K\ne\varnothing$ and $|K|-1$ otherwise.
\end{enumerate}
\end{theorem}
\paragraph{Idea of the proof.} In a given ordering, an early contact can prevent every reversal. Across the entire class, each possible first pair has to be covered.
\paragraph{Scope.} Lean verifies feasibility of every contact pattern and both minima. The statements \texttt{minimum\_graph\_contacts} and \texttt{minimum\_class\_contacts} include attainment.
\begin{proof}
No new equivalences arise by induced restriction. In a fixed representative let $J_K$ be the shortest prefix of whole SCCs of $K$ containing at least two vertices. The scan in Section~\ref{algorithm} shows that $K$ loses all flexibility exactly when a contact meets $P_K\cup J_K$. The new reference is an additional outsider. An arbitrary member can reorient $K$ freely, leaving its external parents unchanged. Without a parent contact, two uncontacted labels can be placed first in a transitive ordering and then interchanged. Conversely at most one uncontacted label in $K$ precludes any such prefix. This proves the two local tests.

One interblock arrow forces a complete direction by the two uniform exterior conditions. Transitivity follows from the middle block's shortcuts. For incomparable blocks $K,L$ the sets $P_K\cup K$ and $P_L\cup L$ are disjoint. A shared parent would be adjacent to an outsider of $K$, which is forbidden. Thus the minimal blocks impose additive lower bounds. For the first objective contact a vertex in the first SCC of each minimal block. For the second, contact a parent if available and otherwise all but one member. Each chosen contact is a parent of every strict successor by the shortcuts. This achieves both bounds.
\end{proof}
For example, in the transitive order $1,2,3$ one contact at 1 singles out this graph. The orders $2,3,1$ and $3,2,1$ remain equivalent to each other. On an unrestricted drift space, by contrast, $m$ references with common decay and cross noise $B$ give cross covariance $V=(\lambda I-M)^{-1}B$. The difference must satisfy $HV=0$, so $HS$ is an arbitrary skew matrix killing $S^{-1}V$. The remaining dimension is $\binom{n-\rank B}2$. Even with varying decays $\rank V\le m$, so $n-1$ references are necessary for uniform unrestricted recovery.

\subsection{One time statistic}\label{timeobs}
For a stationary zero-mean Ornstein--Uhlenbeck process, integrating the linear equation gives $X_t=e^{tM}X_0$ plus a stochastic integral of independent future increments. Hence $\E X_tX_0\T=e^{tM}S$. Fix $w$ and either a lag $\tau>0$ or a filter rate $\lambda>0$ in advance. The two alternatives are
\[
 g_t=w\T e^{tM}Sw,\qquad
 f_\lambda=\int_0^\infty e^{-\lambda t}g_t\,dt=w\T(\lambda I-M)^{-1}Sw.
\]
The latter is one scalar functional of a whole curve and requires different data from a single lag.
\begin{theorem}\label{time}
For diagonal noise and $n\ge2$, $S$ together with either $g_\tau$ or $f_\lambda$ determines the drift generically on each simple support among all simple supports precisely when $w$ meets at least $n-1$ labels, for this uniform-over-supports guarantee. For arbitrary SPD noise almost every fixed $w$ works simultaneously for all supports. Exceptions in drift space are algebraic for the filter and contained in a measure-zero real analytic set for the lag.
\end{theorem}
\paragraph{Idea of the proof.} One wrong orientation suffices to produce a pair on which the time statistic differs. A finite union of exceptional sets then handles all competitors.
\paragraph{Scope.} Lean proves the diagonal filter criterion in \texttt{diagonal\_filter\_criterion}. The theorem \texttt{filter\_generic} reduces recovery at arbitrary $C$ to a separating example for each rival tournament. For arbitrary positive definite noise, \texttt{generic\_spd\_filter} gives one nonzero polynomial whose zero set contains all exceptional projections. The nullity in measure of this set, the stochastic integral and the lag argument are conventional.
\begin{proof}
For each incompatible tournament select a reversed true arrow. On this pair normalize the noise diagonals to 2 by diagonal scaling, transforming the projection by inverse transpose. Write
\[
 U=\begin{pmatrix}u&t\\t&v\end{pmatrix},\quad
 C_{\rm pair}=2D=2\begin{pmatrix}1&c\\c&1\end{pmatrix},\quad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The two drifts $M_\pm=(-D+k_\pm J)U^{-1}$ have $k_+=c-t/u$ and $k_-=t/v-c$ by the forbidden entries. They share trace $T=-\tr(DU^{-1})$, but their determinants $\Delta_\pm=(1-c^2+k_\pm^2)/\det U$ differ for $u=1,v=2$ and small nonzero $t\ne4c/3$. For any nonzero pair projection $z$, the two-dimensional inverse gives
\[
 f_{\lambda,\pm}=\frac{z\T[(\lambda-T)U-D]z}{\lambda^2-\lambda T+\Delta_\pm}.
\]
The numerator is positive since $-T$ exceeds the largest eigenvalue of $U^{-1/2}DU^{-1/2}$. For the lag, both initial values are $z\T Uz$ and both first derivatives are $-z\T Dz$. Cayley--Hamilton gives
\[
 g_+''(0)-g_-''(0)=-(\Delta_+-\Delta_-)\,z\T Uz.
\]
Thus small positive lags separate. For a preassigned lag multiply both drifts by $a>0$ and use covariance $U/a$ at unchanged noise. The gap becomes $(g_+(a\tau)-g_-(a\tau))/a$, nonzero for small $a$.

For diagonal noise activate just the chosen edge, using independent negative diagonal remainder. The rival recovers the reversed pair with the same remainder by uniqueness. Conversely if two labels are missed, a graph containing just their edge cannot be distinguished from its reverse by the whole projected curve.

For general noise use the scaled limit in Lemma~\ref{restrict} retaining the pair. First choose $w$ supported on this pair, unchanged by scaling the remainder. At the limit both completed drifts are the pair solutions extended by zero by uniqueness. The exponential and positive-rate resolvent are continuous there. At some finite scaling the original scalar gap is therefore nonzero. At that witness the gap is a nonzero quadratic polynomial in the original $w$. Avoid the finite union of these zero sets over supports and incompatible tournaments.

Finally the stable allowed domain is connected since the segment to $-I$ stays stable. Each rival difference is rational for the filter and real analytic for the lag. Clear denominators in the first case. In the second a nontrivial real analytic function has null zero set (locally, at each zero some directional derivative of finite order is nonzero, so slice along that direction and apply Fubini on a countable cover). Take the finite union. Completions containing the true graph recover the same drift.
\end{proof}
A finite decoder can therefore solve once per tournament at the observed $S$ and retain the drifts matching the scalar reading. The number of candidates can be exponential.

\subsection{Precision}
Theorem~\ref{time} concerns exact readings. Even when every candidate predicts a different number, two predictions may be too close to distinguish at the available precision.
Normalize $g_\tau$ and $\lambda f_\lambda$ by $w\T Sw$ for $w\ne0$. The first lies in $[-1,1]$ by stationarity and Cauchy--Schwarz. Integration gives the upper bound 1 for the second. Positivity follows by putting $A=\lambda I-S^{-1/2}MS^{1/2}$ and using $A^{-1}+A^{-\mathsf T}=A^{-\mathsf T}(A+A\T)A^{-1}\succ0$.

For $2^f$ distinct compatible drifts, $f>0$, consider $m$ normalized readings in a cube of side $b$, with $b=2$ for lags and $b=1$ for filters. Cubes of side the minimum sup-distance $\delta$ around these predictions have disjoint interiors. Thus
\[
 2^f\delta^m\le(b+\delta)^m,\qquad
 \delta\le\frac{b}{2^{f/m}-1}.
\]
There is also a discrete proof, formalized as \texttt{precision\_bound}. Translate the cube to $[0,b]^m$ and round each coordinate $x$ down to $\lfloor x/\delta\rfloor$, assuming $\delta>0$. Two points with the same code differ by less than $\delta$ in every coordinate. Hence $2^f\le(1+\lfloor b/\delta\rfloor)^m$, which implies the displayed bound. Coincident predictions have $\delta=0$ and already preclude discrimination.

A generic SPD input on a complete skeleton has $f=\binom n2$, since each allowed tournament coefficient is a rational function nonzero somewhere by choosing a stable drift using it. At $n=10$ some pair of single lag readings differs by at most $5.69\cdot10^{-14}$. Uniform discrimination under bounded normalized lag error $e$ requires $\delta>2e$, hence $m>f/\log_2(1+1/e)$. At $n=10$ and $e=0.01$ at least seven readings are necessary, with no sufficiency guarantee.
\section{Choosing a measurement}\label{measure}
How accurately would we have to measure the two systems in \eqref{pair} to tell them apart? We compare the reference and lag designs for this pair, then change one variance to see when the lag loses all directional information.

\paragraph{A reference measurement.} Add a reference of decay one to $A$, with
\[
 C=\begin{pmatrix}2&0&1\\0&2&0\\1&0&2\end{pmatrix},\qquad
 S=\begin{pmatrix}1&1/3&1/2\\1/3&2/3&1/6\\1/2&1/6&1\end{pmatrix}.
\]
The noise eigenvalues are $1,2,3$ and $\det S=5/12$. In the reverse orientation $2\to1$, variables 2 and 3 evolve autonomously with decay rates $d_i=-M_{ii}>0$. Their cross equation is $(d_2+d_3)S_{23}=C_{23}$. Since $C_{23}=0$, the rival predicts zero where we observe $1/6$. Even allowing leakage $|C_{23}|\le\eta$, a lower bound $d_0>0$ on the sum of their decay rates gives the rejection rule $|\widehat S_{23}|>e_S+\eta/d_0$ for covariance error bounded by $e_S$. Without that bound on rates, autonomy still gives
\[
 |\rho_{23}(S)|=\frac{2\sqrt{d_2d_3}}{d_2+d_3}|\rho_{23}(C)|\le|\rho_{23}(C)|
\]
for positive decays $d_i$ and correlations $\rho$. Here the observed correlation is $1/\sqrt{24}$.

\paragraph{A time measurement.} Keep two variables and take $w=(1,1)\T$. Then $g_0=7/3$, and $f_1$ is $11/9$ versus $88/75$, a normalized difference of $11/525$. Matrix exponentiation gives
\[
 g_A(t)=\frac{8e^{-t}-e^{-2t}}3,\qquad
 g_B(t)=\left(\frac73+\frac32t\right)e^{-3t/2}.
\]
Writing $d=g_A-g_B$ yields $3e^{3t/2}d'(t)=6+27t/4-8e^{t/2}+2e^{-t/2}$. This starts at zero with positive derivative, is strictly concave and tends to $-\infty$. The sole positive root maximizes the gap. It lies between $1.557956398$ and $1.557956399$, with gap in $(0.09547279,0.09547282)$. These brackets follow by bounding $e^x$ at half the two endpoints by its degree-22 Taylor sum and adding at most $x^{23}/(23!(1-x/24))$ for the upper bound, then using interval arithmetic. The simpler lag $\log 4$ gives $(17-9\log4)/48$, over 98\% of the maximum. With exact $S,C$ and these two candidates, an absolute error below half the gap guarantees correct nearest prediction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=28cm]
\foreach \v in {.025,.05,.075,.1}{\draw[gray!35,thin](0,\v)--(7,\v);\node[left,font=\scriptsize] at (0,\v){$\v$};}
\draw[->](0,0)--(7.25,0) node[right,font=\small] {$t$};
\draw[->](0,0)--(0,.114) node[right,font=\small] {$g_A(t)-g_B(t)$};
\foreach \x in {0,...,7}{\draw[thin](\x,0)--(\x,-.002) node[below,font=\scriptsize] {$\x$};}
\draw[sea,very thick] plot[smooth] coordinates {(0,0.00000000) (0.05,0.00068376) (0.1,0.00256472) (0.15,0.00541120) (0.2,0.00902068) (0.25,0.01321674) (0.3,0.01784635) (0.35,0.02277739) (0.4,0.02789634) (0.45,0.03310629) (0.5,0.03832507) (0.55,0.04348362) (0.6,0.04852439) (0.65,0.05340010) (0.7,0.05807244) (0.75,0.06251097) (0.8,0.06669218) (0.85,0.07059857) (0.9,0.07421784) (0.95,0.07754222) (1,0.08056780) (1.05,0.08329400) (1.1,0.08572303) (1.15,0.08785947) (1.2,0.08970984) (1.25,0.09128231) (1.3,0.09258632) (1.35,0.09363236) (1.4,0.09443172) (1.45,0.09499627) (1.5,0.09533829) (1.55,0.09547032) (1.6,0.09540500) (1.65,0.09515499) (1.7,0.09473284) (1.75,0.09415093) (1.8,0.09342138) (1.85,0.09255602) (1.9,0.09156633) (1.95,0.09046338) (2,0.08925784) (2.05,0.08795994) (2.1,0.08657945) (2.15,0.08512568) (2.2,0.08360747) (2.25,0.08203317) (2.3,0.08041071) (2.35,0.07874750) (2.4,0.07705054) (2.45,0.07532636) (2.5,0.07358106) (2.55,0.07182033) (2.6,0.07004944) (2.65,0.06827328) (2.7,0.06649635) (2.75,0.06472280) (2.8,0.06295644) (2.85,0.06120075) (2.9,0.05945887) (2.95,0.05773369) (3,0.05602779) (3.05,0.05434349) (3.1,0.05268288) (3.15,0.05104778) (3.2,0.04943983) (3.25,0.04786044) (3.3,0.04631083) (3.35,0.04479205) (3.4,0.04330498) (3.45,0.04185034) (3.5,0.04042871) (3.55,0.03904055) (3.6,0.03768617) (3.65,0.03636580) (3.7,0.03507953) (3.75,0.03382740) (3.8,0.03260932) (3.85,0.03142515) (3.9,0.03027468) (3.95,0.02915761) (4,0.02807361) (4.05,0.02702229) (4.1,0.02600321) (4.15,0.02501589) (4.2,0.02405982) (4.25,0.02313445) (4.3,0.02223920) (4.35,0.02137349) (4.4,0.02053671) (4.45,0.01972821) (4.5,0.01894736) (4.55,0.01819351) (4.6,0.01746600) (4.65,0.01676415) (4.7,0.01608731) (4.75,0.01543480) (4.8,0.01480596) (4.85,0.01420013) (4.9,0.01361663) (4.95,0.01305483) (5,0.01251406) (5.05,0.01199369) (5.1,0.01149309) (5.15,0.01101164) (5.2,0.01054871) (5.25,0.01010372) (5.3,0.00967607) (5.35,0.00926518) (5.4,0.00887049) (5.45,0.00849145) (5.5,0.00812750) (5.55,0.00777814) (5.6,0.00744284) (5.65,0.00712109) (5.7,0.00681243) (5.75,0.00651636) (5.8,0.00623243) (5.85,0.00596019) (5.9,0.00569920) (5.95,0.00544904) (6,0.00520931) (6.05,0.00497961) (6.1,0.00475955) (6.15,0.00454875) (6.2,0.00434687) (6.25,0.00415356) (6.3,0.00396846) (6.35,0.00379127) (6.4,0.00362167) (6.45,0.00345935) (6.5,0.00330402) (6.55,0.00315541) (6.6,0.00301323) (6.65,0.00287722) (6.7,0.00274714) (6.75,0.00262274) (6.8,0.00250379) (6.85,0.00239005) (6.9,0.00228131) (6.95,0.00217737) (7,0.00207802)};
\draw[dashed,thin](1.558,0)--(1.558,.095473);
\fill[ink](1.558,.095473) circle[radius=2pt];
\node[anchor=west,font=\small] at (2.4,.094) {maximum at $t\simeq1.558$};
\end{tikzpicture}
\caption{Absolute population gap for \eqref{pair} in dimensionless time. Both zero lag and very long lags lose the directional signal.}
\end{figure}

For a negative control change both variances to one with covariance $1/3$. The two resulting drifts differ yet give $f_1=40/27$ for this $w$. Equal trace and determinant and equal initial values and derivatives imply identical scalar autocovariance curves for every projection by Cayley--Hamilton. This exact tie is compatible with generic identification.

\paragraph{Open questions.}
Can the signed criterion be evaluated deterministically in polynomial time for all reciprocal graphs? Which structural constraints explain cancellations at intermediate nullity? How do uncertainty sets for $S$ and $C$ change the best choice of a reference or a lag?

\paragraph{Reproducibility and scope.}
All examples are synthetic. The accompanying scripts use rational arithmetic for linear systems and exact symbolic or interval checks for the two-state curves. Fixed seeds reproduce individual witnesses and do not constitute probability evidence. The general results above are mathematical proofs. Lean checks two subsidiary implications, the scalar vanishing step (\texttt{mixed\_zero}) and the parity congruence after path decomposition (\texttt{border\_parity}). Only these two steps have been formalized.

\clearpage\paragraph{AI assistance.}
The author directed the research and its revision. The main AI tools were Gemini Neon and GPT Astra 6.3. AI assistance included developing and checking arguments, writing verification code and revising the exposition. The formal checks apply only to the declarations identified here.
\appendix
\section{Three-variable comparison}
With $C=2I$, $w=\mathbf1$, $\lambda=1$ and
$S=\tfrac1{10}\left(\begin{smallmatrix}11&2&1\\2&14&-1\\1&-1&8\end{smallmatrix}\right)$,
all eight tournament readings differ. In pair order $12,13,23$, a bit 1 directs the smaller label to the larger. The two cycles are 010 and 101. The closest pair, 001 and 000, has gap $36926008625/233401608022068\simeq0.00015821$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.42cm]
\foreach \x/\lab in {0/.551,2/.553,4/.555,6/.557,8/.559}{\draw[thin,gray!45](\x,0)--(\x,8.5);\node[below,font=\scriptsize] at (\x,0){$\lab$};}
\draw[thin](0,0)--(9,0);
\foreach \i/\x/\b in {8/.742204/010,7/1.475310/101,6/2.029104/110,5/2.358900/001,4/2.517108/000,3/2.986403/111,2/7.652089/100,1/8.418018/011}{
\node[left,font=\small\ttfamily] at (0,\i){\b};\draw[thin,gray!55](0,\i)--(\x,\i);\fill[ink](\x,\i) circle[radius=2pt];}
\draw[sea,rounded corners](2.15,3.6) rectangle (2.75,5.4);
\node[right,font=\small] at (2.85,4.5) {closest pair};
\node[font=\small] at (4.5,-1.45) {Normalized filter reading $f_1/(w\T Sw)$};
\end{tikzpicture}
\caption{Each dot is one tournament at the same covariance. Exact readings below use the same order.}
\end{figure}
\begin{center}\small
\begin{tabular}{clcl}\toprule
Bits&Reading&Bits&Reading\\\midrule
010&$64651272039241/117176593641656$&000&$36660551377/66232011357$\\
101&$223899928716977/405266850223957$&111&$28882039/52134924$\\
110&$24341728699/44015276109$&100&$22804615153/40820782023$\\
001&$18661299963/33723682708$&011&$13744527/24569332$\\\bottomrule
\end{tabular}
\end{center}

\section{Two checks on the hypotheses}\label{checks}
\paragraph{A vanishing mixed coefficient.}
A zero at one core covariance cannot substitute for \eqref{identity}. For a direct check use the cycle $1\to2\to3\to1$ and reverse $1\to2$. Set
\[
 U=\tfrac1{20}\begin{pmatrix}20&2&3\\2&21&1\\3&1&19\end{pmatrix},
 \quad C=\begin{pmatrix}2U&R\\R\T&\diag(2,1)\end{pmatrix},
 \quad R=\tfrac1{10}\begin{pmatrix}2&-1\\-2&3\\1&-2\end{pmatrix}.
\]
Use $u=(2,-1,3)\T$, $v=(1,4,-2)\T$ with the two independent scales $Z=[tu,sv]$ and \emph{unscaled} noise, with $P_x=\{3\}$ and $P_y$ empty or $\{3\}$. Also test the two reversed exterior patterns. Both core solutions equal $-I$, so all four first-minus-second mixed coefficients vanish. Changing just $C_{12},C_{21}$ by $1/5$ restores the four signals, respectively
\[
 -\frac{11380160}{250212159},\quad -\frac{71901920}{250212159},\quad
 -\frac{425590}{13169061},\quad -\frac{274540}{13169061}.
\]
Here the mixed coefficient means $\partial_t\partial_s h(0,0)$. To justify differentiation, solve jointly for the drift and $h$. At $Z=0$ the base has $h=0$ since $C_{xy}=0$. The tournament on the core fixes its drift. The cross equations form a square linear system whose homogeneous kernel vanishes by Lemma~\ref{unique} on matrices with only cross blocks. In the full linearization at fixed $Z$, the two witness diagonal equations first force both diagonal variations to vanish. The hole equation then forces the variation of $h$ to vanish, with coefficient $-(C_{xx}+C_{yy})/2$. Simplicity kills the remaining drift variation. The implicit function theorem therefore gives a local analytic solution.

The numbers above are obtained by solving the chart derivative system separately for each graph. At mixed order the forcing is $-L_{S_s}(M_t)-L_{S_t}(M_s)$, with subscripts denoting partial derivatives at zero. The exceptional base therefore hides a discrepancy visible in the full model.

\paragraph{Why a single support deficit can miss a dimension.}
For the two layered examples in Section~\ref{rank}, compare the rank theorem with the following candidate count. For a kernel candidate $H=SB$ with $B$ skew, take $B$ supported on $W\times W$ for a subset $W$ of size $s\ge2$. At row $j$ let $m_j$ count forbidden arrows from $W$ into $j$. Every pair shares an ancestor here. A group of rows $g$ imposes at most
\[
 c(g)=\min\left\{\sum_{j\in g}m_j,\ \binom{s}{2}-\binom{\max(s-|g|,0)}2\right\}
\]
constraints, since the full contractions kill every alternating form annihilating the span of those row vectors restricted to $W$. Thus $\binom s2-\min_{\mathcal P}\sum_{g\in\mathcal P}c(g)$ over row partitions is a lower bound. The same bound applies with reversed graph and precision matrix because $H\T=-S^{-1}(SBS)$.

For $n=6,7$ the maximum over $W$ is one in each direction. To reproduce the finite check, recursively insert the next label as a singleton or into each existing part, evaluating the displayed minimum for every subset. This visits 203 and 877 partitions respectively per subset. Taking the maximum of the two bounds and the global excess still gives one. The two independent reversible pairs give two, so every positive-size transfer minor cancels. This is the distinction between counting one supported ambiguity and computing the joint rank.
\section{Guide to the formal results}\label{formal}
The Lean statements use finite types of labels. A graph is a relation $G$ on the labels. Its values on equal labels have no effect on the allowed drift entries. The predicate \texttt{Supported} reads the graph in source-to-target order, so $G(j,i)$ permits $M_{ij}$. The predicate \texttt{Realizes} includes both $S\succ0$ and existence of a supported solution to \eqref{model}. This is the algebraic model in Section~1. Passage from the stochastic differential equation to that model is conventional.

The \href{https://github.com/lixiviant-ai/palomar-cyclic-lyapunov-models/tree/5624ce043d2e6069c5e1b2e98f46e336e2b4a116}{Lean companion} uses the namespace \texttt{CyclicLyapunov}.
\begin{description}\raggedright
\item[Equivalence.] \texttt{model\_classification} characterizes equality by a common skeleton and coverage of all changed arrows. The version \texttt{canonical\_blocks} uses maximal cores. The implication \texttt{block\_equivalence} proves simultaneous sufficiency for any changes covered by admissible cores. The criterion uses the initial graph for every core. \texttt{disjoint\_cores} separates maximal cores and \texttt{interval\_test} gives the smallest candidate for one arrow. The cubic scan is analyzed in Section~3.
\item[Restrictions.] \texttt{induced\_models} proves inclusion on every induced set. \texttt{reversal\_twins} forces identical closed neighborhoods. \texttt{witness\_constraint} proves Lemma~\ref{witness} for two witnesses indexed by Boolean values. \texttt{isolated\_noise} is the ancestral noise exclusion. \texttt{five\_separation} checks the displayed example. The theorem \texttt{no\_bounded\_test} gives the arbitrary-size obstruction, including every proper restriction.
\item[Counting.] \texttt{dag\_marked\_sum} counts pairs on actual labelled DAGs. The proof of \texttt{dag\_class\_limits} matches marked pairs to nonterminal vertices and counts the class by independent permutations of maximal blocks. Only Robinson's asymptotic is assumed. \texttt{cyclic\_ambiguity} takes the event sizes, intersection bounds, exceptional-set bound and class behavior outside that set. \texttt{cyclic\_graph\_mean} uses a finite encoding, an upper bound on class size and a family of tournament examples. Section~4 supplies the combinatorial interpretation of these inputs.
\item[Reciprocity.] The criterion \texttt{graph\_unique\_iff\_rank} tests uniqueness at one attained covariance. \texttt{graphRanks\_max} gives attainment. \texttt{resolution\_bound}, \texttt{resolution\_equality} and \texttt{resolution\_criterion} treat the dimension bound, its consequences for each resolution and the converse by single reversals. \texttt{weighted\_rank} uses a truncated determinant polynomial. Its multiplication is the summation over walks in Section~5. \texttt{trial\_bound} proves the finite probability estimate and covariance bounds. The passage to genericity, the signed linkage description and examples use the conventional arguments in that section.
\item[Measurement.] \texttt{reference\_threshold} compares models of graphs containing the same isolated reference. It uses the equivalent condition that no pair of ordinary labels misses both contacts. The statement \texttt{fixed\_decay\_generic} assumes this contact condition, fixes the positive true decay and allows unknown rival decay. The results \texttt{feasible\_contacts}, \texttt{minimum\_graph\_contacts} and \texttt{minimum\_class\_contacts} give feasibility and the two design optima.
\item[Time and precision.] The proof of \texttt{diagonal\_filter\_criterion} combines \texttt{filter\_generic} with explicit witnesses. The obstruction \texttt{missed\_pair\_obstruction} works even for correlated noise. The lag argument is conventional. The estimate \texttt{precision\_bound} applies once the ranges of the readings are known.
\end{description}
The numerical calculations in Section~7 and the first two appendices illustrate the claims at particular parameter values. They are separate from the Lean proofs.

\paragraph{Why the filter proof works at correlated noise.}
The formal proof avoids a limiting argument for the filter. For a rival reversing $i\to j$, take $M=-I+2tE_{ji}$ with small $t>0$. Choose $t$ so that $S_{ji}(S^{-1})_{ji}\ne0$. Indeed, writing $P=C^{-1}$, the only exclusions are $-C_{ji}/C_{ii}$ and $P_{ij}/P_{jj}$. The first follows from $2S_{ji}=C_{ji}+tC_{ii}$. For the second, put $B=I-tE_{ji}$. Then $BSB\T=C/2+t^2S_{ii}E_{jj}$, and the rank-one inverse formula gives $(S^{-1})_{ji}=2(P_{ji}-tP_{jj})/(1+2t^2S_{ii}P_{jj})$.

For a rival $N$ at $S$, set $D=\lambda S+C/2$, $K=MS+C/2$ and $J=NS+C/2$. Both $K$ and $J$ are skew. The resolvent times $S$ equals $S(D-K)^{-1}S$. Equality of filter readings for every $w$ would imply $K\T D^{-1}K=J\T D^{-1}J$, since the inverse of the symmetric part of $(D-K)^{-1}$ is $D+K\T D^{-1}K$. Thus $K$ and $J$ have the same kernel. But $K=t(E_{ji}S-SE_{ij})$ has rank two. On the common two-dimensional orthogonal complement of the kernel, skew forms are proportional, so the Gram identity forces $J=\pm K$. This would give $N_{ji}=2t$ or $2tS_{ji}(S^{-1})_{ji}$, both forbidden. Each rival therefore supplies a nonzero quadratic in $w$. Their product gives the simultaneous exception in \texttt{generic\_spd\_filter}.

\end{document}